\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A Tauberian Theorem for Taylor Series with Arbitrary Boundary Singular Sets},pdfauthor={Yiyuan Wang, Ao Xiao, and Fangfang Zhou}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\,d}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\begin{document}

\title[A Tauberian Theorem for Taylor Series]{A Tauberian Theorem for Taylor Series with Arbitrary Boundary Singular Sets}

\author[Y. Wang]{Yiyuan Wang}
\address{College of Mathematics and Statistics, Northwest Normal University,
Lanzhou 730070, China}
\email{15705694682@163.com}

\author[A. Xiao]{Ao Xiao\texorpdfstring{$^{*}$}{}}
\address{College of Mathematics and Statistics, Northwest Normal University,
Lanzhou 730070, China}
\email{xiaoao2math@163.com}

\author[F. Zhou]{Fangfang Zhou}
\address{College of Mathematics and Statistics, Northwest Normal University,
Lanzhou 730070, China}
\email{xcwdcsy111@163.com}
\thanks{$^{*}$Corresponding author: Ao Xiao.}

\subjclass[2020]{Primary 30B10; Secondary 30B40, 40E05, 42A16, 46F20}
\keywords{Taylor series, boundary singularities, Tauberian theorem, right limits, boundary distributions}

\begin{abstract}
Let \(f(z)=\sum_{n\ge0}a_nz^n\) be holomorphic in the unit disc.
If the partial sums are bounded at each singular point on the
unit circle, then \(a_n\to0\). The bound may depend on the point,
and the singular set may have arbitrary linear measure. The series
thus converges to \(f\) uniformly on compact regular arcs, answering
Problem~5.72 in Hayman--Lingham affirmatively. The proof uses
Baire's theorem on the support of a right-limit distribution
and weak boundary traces of its Cauchy transform.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let \(\D=\{z\in\C:|z|<1\}\), \(\T=\partial\D\), and
\(f\in\mathcal O(\D)\). Write
\[
        f(z)=\sum_{k\ge0}a_kz^k,\qquad
        S_N(z)=\sum_{k=0}^Na_kz^k,\qquad S_{-1}=0.
\]
A point \(\zeta\in\T\) is regular if \(f\) extends holomorphically
through \(\zeta\), in which case \(f(\zeta)\) denotes the extended
value. The remaining points form the closed singular set.

Motivated by the Katznelson--Tzafriri theorem
\cite{KatznelsonTzafriri1986}, Allan, O'Farrell, and Ransford
\cite{AllanOFarrellRansford1987} proved that if the singular set
has linear measure zero and the partial sums are uniformly bounded
there, then \(S_N(\zeta)\to f(\zeta)\) at every regular point.
Ransford asked whether the measure restriction could be dropped
\cite[Problem~5.72]{HaymanLingham2019}. O'Farrell
\cite[Problem~6.1]{OFarrell2006} asked whether the same uniform
bound forces \(a_n\to0\). If the singular set is a proper subset of \(\T\), convergence at any
regular point implies \(a_n\to0\), and the Fatou--Riesz theorem
\cite{Fatou1906,Korevaar2004} gives the converse. If the singular set
is all of \(\T\), the original uniform bound implies \(a_n\to0\)
by Parseval's identity.

For a closed null set \(E\), Debruyne and Vindas
\cite[Theorem~6.4]{DebruyneVindas2019} proved coefficient decay
under pointwise boundedness on \(E\) and local pseudofunction
boundary behaviour on \(\T\setminus E\). For quantitative results
see Ransford \cite{Ransford1988}, and for the operator-theoretic
background see Batty and Seifert \cite{BattySeifert2022}.

We retain holomorphic continuation off \(E\) and allow \(E\) to
have arbitrary linear measure. A separate bound at each point
of \(E\) suffices.

\begin{samepage}
\begin{theorem}\label{thm:main}
Let \(E\subseteq\T\) be closed and let \(f\in\mathcal O(\D)\) extend
holomorphically through every point of \(\T\setminus E\). If
\begin{equation}\label{eq:main-hypothesis}
        \sup_{N\ge0}|S_N(\zeta)|<\infty
        \qquad\text{for each }\zeta\in E,
\end{equation}
then \(a_n\to0\) as \(n\to\infty\).
\end{theorem}
\end{samepage}

\begin{corollary}\label{cor:ransford}
Let the Taylor series of \(f\) have radius of convergence \(1\)
and let \(E\) be its singular set on \(\T\). Under
\eqref{eq:main-hypothesis}, \(S_N(\zeta)\to f(\zeta)\) at every
\(\zeta\in\T\setminus E\), uniformly on compact subarcs of
\(\T\setminus E\).
\end{corollary}

Corollary~\ref{cor:ransford} answers Ransford's question.
Remark~\ref{rem:measure} shows that \eqref{eq:main-hypothesis}
is strictly weaker than his uniform bound even for a closed arc.

\subsection{Proof strategy}\label{subsec:proof-strategy}
If \(a_n\not\to0\), we extract a two-sided right limit
\(b_k=\lim_j a_{n_j+k}\) with \(b_0\ne0\). The distribution \(B\)
with Fourier coefficients \(b_k\) has nonempty support \(K\subseteq E\).
Its Cauchy transform continues across \(\T\setminus K\).
This is the distributional form of the reflectionless property
of right limits, which goes back to Agmon \cite{Agmon1949}.
See Breuer and Simon \cite[Theorem~1.3]{BreuerSimon2011} for
bounded coefficients and Sauzin and Tiozzo \cite{SauzinTiozzo2017}
for related continuation results.

By Baire's theorem, the partial sums are uniformly bounded on
some nonempty relatively open subset of \(K\). Lemma~\ref{lem:local}
rules this out. Near a point of this subset, Abel summation and
the maximum modulus principle bound the Cauchy transform on both
sides of \(\T\). Weak traces on Lipschitz graphs then force its
jump to vanish on an open arc meeting \(K\).

\subsection{Organization of the paper}\label{subsec:organization}
Section~\ref{sec:preliminaries} establishes three auxiliary tools:
the support property of right-limit distributions, Abel estimates for the
shifted series, and weak trace continuity on Lipschitz graph domains.
Section~\ref{sec:proof-main} proves the local support-elimination lemma
and then Theorem~\ref{thm:main} and Corollary~\ref{cor:ransford}.
Section~\ref{sec:remarks} discusses the hypotheses and gives a
residual-set property of nonzero right-limit distributions.

\subsection{Methodology}\label{subsec:methodology}
The authors made substantial use of ChatGPT (OpenAI; model
GPT-6.2 Sol, used from 25~November to 20~December 2026) in
obtaining the results of this paper and in preparing the
manuscript.

ChatGPT proposed passing to a right-limit distribution and
applying Baire's theorem to its support. It supplied the
proofs of Theorem~\ref{thm:main},
Corollary~\ref{cor:ransford} and
Lemmas~\ref{lem:right-limit}--\ref{lem:local}, constructed the
example in Remark~\ref{rem:measure}, assisted with the
literature search, and drafted the manuscript.

\emph{Author contributions.} A.X.\ selected Problem~5.72 of
Hayman--Lingham, provided ChatGPT with the problem and the
known results, asked whether the uniform bound could be
weakened to a separate bound at each point of the singular
set, and revised and finalised the manuscript. Y.W.\ checked
every step of Lemmas~\ref{lem:abel} and~\ref{lem:local} and
the proofs of Theorem~\ref{thm:main} and
Corollary~\ref{cor:ransford}. F.Z.\ checked
Lemmas~\ref{lem:right-limit} and~\ref{lem:trace} and the
examples in Section~\ref{sec:remarks}, and compared the cited
problem and theorem numbers with the original sources.

No other mathematical software or formal proof assistant was
used, and no research data were generated. All authors have
read and approved the final manuscript and take full
responsibility for its correctness and content.

\section{Preliminaries}\label{sec:preliminaries}

We use the bilinear pairing on \(\T\), normalised by
\(\dd\theta/(2\pi)\), and write
\(\widehat U(k)=\langle U,e^{-ik\theta}\rangle\) for
\(U\in\mathcal D'(\T)\). Two integrations by parts give
\[
       |\widehat\varphi(k)|
       \le \frac{C}{1+k^2}\big(\|\varphi\|_\infty+\|\varphi''\|_\infty\big),
       \qquad \varphi\in C^\infty(\T).
\]
Each bounded sequence \((b_k)_{k\in\Z}\) thus defines a distribution \(B\) by
\(\langle B,\varphi\rangle=\sum_{k\in\Z}b_k\widehat\varphi(-k)\).
For the Fourier conventions used here, see Katznelson \cite{Katznelson2004}.

A \emph{right limit} of a bounded sequence \((a_k)_{k\ge0}\) is a
two-sided sequence \((b_k)_{k\in\Z}\) such that
\(a_{n_j+k}\to b_k\) for every fixed \(k\in\Z\) along some
\(n_j\to\infty\). Diagonal extraction gives a right limit along
a subsequence of any sequence of indices tending to infinity.

\begin{lemma}\label{lem:right-limit}
Let \(f\) have bounded Taylor coefficients. For any right limit
\((b_k)_{k\in\Z}\) of these coefficients, let \(B\) be the
distribution with \(\widehat B(k)=b_k\). Its support
\(K=\supp B\) is contained in the singular set of \(f\).
The Cauchy transform
\begin{equation}\label{eq:cauchy}
        C(z)=\left\langle B(\theta),
                     \frac{1}{1-ze^{-i\theta}}\right\rangle,
        \qquad |z|\ne1,
\end{equation}
extends holomorphically to \(\C\setminus K\) and satisfies
\begin{equation}\label{eq:gluing}
        C(z)=
        \begin{cases}
             \displaystyle\sum_{k\ge0}b_kz^k,& |z|<1,\\[4pt]
             \displaystyle-\sum_{k<0}b_kz^k,& |z|>1.
        \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Extend \(a_k\) by zero for \(k<0\) and let \(\widehat U(k)=a_k\).
Absolute summability of the Fourier coefficients of each smooth
test function gives, by dominated convergence,
\[
        f(re^{i\theta})\longrightarrow U\quad(r\to1^-),\qquad
        e^{-in_j\theta}U\longrightarrow B\quad(j\to\infty)
        \qquad\text{in }\mathcal D'(\T),
\]
since the \(k\)-th Fourier coefficient of \(e^{-in_j\theta}U\)
is \(a_{n_j+k}\). On any regular arc \(V\), \(U\) agrees with \(f\).
For a smooth \(\varphi\) supported in \(V\),
the Riemann--Lebesgue lemma gives
\[
        \langle B,\varphi\rangle
        =\lim_{j\to\infty}\int_V
             e^{-in_j\theta}f(e^{i\theta})\varphi(\theta)
                    \frac{\dd\theta}{2\pi}=0.
\]
Hence \(K\) contains only singular points.
The kernel in \eqref{eq:cauchy} expands as
\(\sum_{k\ge0}z^ke^{-ik\theta}\) for \(|z|<1\) and as
\(-\sum_{m\ge1}z^{-m}e^{im\theta}\) for \(|z|>1\).
Both expansions converge in \(C^\infty(\T)\), giving
\eqref{eq:gluing}. At any \(z_0\in\T\setminus K\), inserting a
smooth cutoff equal to one near \(K\) and zero near \(z_0\)
preserves the pairing and gives the desired continuation.
\end{proof}

For \(n\ge0\) define
\begin{equation}\label{eq:shifted}
        F_n(z)=\sum_{k\ge0}a_{n+k}z^k,\quad |z|<1,\qquad
        P_n(z)=\sum_{k=-n}^{-1}a_{n+k}z^k,\quad z\ne0.
\end{equation}
With \(P_0=0\),
\begin{equation}\label{eq:shift-identity}
        F_n(z)+P_n(z)=z^{-n}f(z),\qquad 0<|z|<1.
\end{equation}

For a nonempty closed set \(L\subseteq\T\), let
\(A=\{x\in\R:e^{ix}\in L\}\) and set
\[
        d(x)=\dist(x,A),\qquad
        \Omega^+=\{x+iy:y>d(x)\},\qquad
        \Omega^-=\{x+iy:y<-d(x)\}.
\]
The function \(d\) is \(2\pi\)-periodic and \(1\)-Lipschitz.

\begin{lemma}\label{lem:abel}
If \(|S_N|\le M\) on \(L\) for every \(N\), then for \(n\ge0\),
\(x\in\R\), and \(t>0\),
\begin{equation}\label{eq:abel-ratio}
       \max\big\{|F_n(e^{ix-t})|,|P_n(e^{ix+t})|\big\}
       \le 2M\left(1+\frac{d(x)}{e^t-1}\right).
\end{equation}
In particular,
\begin{equation}\label{eq:abel-cones}
       |F_n(e^{iw})|\le4M\quad(w\in\Omega^+),\qquad
       |P_n(e^{iw})|\le4M\quad(w\in\Omega^-).
\end{equation}
\end{lemma}

\begin{proof}
Choose \(u\in A\) with \(|x-u|=d(x)\) and set \(\zeta=e^{iu}\).
For \(\ell\ge0\) put
\[
 B_\ell^+=\sum_{k=0}^{\ell}a_{n+k}\zeta^k,\qquad
 B_\ell^-=\sum_{k=1}^{\min(\ell,n)}a_{n-k}\zeta^{-k}.
\]
Multiplication by \(\zeta^n\) turns each sum into a difference of
two partial sums at \(\zeta\), so \(|B_\ell^\pm|\le2M\).
With \(q_\pm=e^{-t\pm i(x-u)}\), Abel summation gives
\[
 F_n(e^{ix-t})=(1-q_+)\sum_{\ell\ge0}B_\ell^+q_+^\ell,\qquad
 P_n(e^{ix+t})=(1-q_-)\sum_{\ell\ge0}B_\ell^-q_-^\ell.
\]
Both series converge absolutely. Since
\[
 \frac{|1-q_\pm|}{1-e^{-t}}
 \le 1+\frac{e^{-t}|x-u|}{1-e^{-t}}
 =1+\frac{d(x)}{e^t-1},
\]
we obtain \eqref{eq:abel-ratio}. For \(t\ge d(x)\) the last
expression is at most two, giving \eqref{eq:abel-cones}.
\end{proof}

For background on boundary values in the disc, see Duren
\cite{Duren1970}. On the domains \(\Omega^\pm\) we use the
following continuity property of weak traces.

\begin{lemma}\label{lem:trace}
Let \(g:\R\to\R\) be Lipschitz and
\(\Omega=\{x+iy:y>g(x)\}\). Every bounded holomorphic function
\(H\) on \(\Omega\) has a trace \(H^*\) satisfying
\(\|H^*\|_\infty\le\|H\|_\infty\) and
\begin{equation}\label{eq:trace-def}
        H(x+i(g(x)+t))\overset{*}{\rightharpoonup} H^*(x)
        \quad\text{in }L^\infty(I)\quad(t\to0^+)
\end{equation}
for every bounded interval \(I\). If \(H_j\) are uniformly bounded
and holomorphic on \(\Omega\) and converge locally uniformly to \(H\),
then \(H_j^*\overset{*}{\rightharpoonup}H^*\) in \(L^\infty(I)\).
The same assertions hold below a Lipschitz graph, with approach
from below.
\end{lemma}

\begin{proof}
Since \(\Omega\) is simply connected, \(H\) has a primitive \(Q\).
Let \(D=\|H\|_\infty\) and \(q_t(x)=Q(x+i(g(x)+t))\).
Vertical integration gives a limit \(q(x)\) as \(t\to0^+\)
with \(|q_t(x)-q(x)|\le Dt\). The chain rule gives
\begin{equation}\label{eq:chain-graph}
       q_t'(x)=H(x+i(g(x)+t))(1+i g'(x))\quad\text{a.e.}
\end{equation}
The functions \(q_t\) are locally absolutely continuous with
\(|q_t'|\le D(1+\operatorname{Lip}(g))\), so \(q\) is Lipschitz.
Integration by parts against smooth compactly supported tests gives
\(q_t'\to q'\) distributionally. The uniform derivative bound
extends this convergence by density to all \(L^1\) tests of bounded
support. Since \(|1+i g'|\ge1\), we may test with
\(\psi/(1+i g')\) for any such \(\psi\). By \eqref{eq:chain-graph}
this proves \eqref{eq:trace-def} with \(H^*=q'/(1+i g')\).
The bound on \(H^*\) follows by weak-* convergence.

Now let \(D\) bound all \(H_j\) and \(H\). Normalise their
primitives to vanish at a common point. Integration along paths
gives \(Q_j\to Q\) locally uniformly. Comparing each primitive
on \(y=g(x)+t\) with its boundary value gives, for each \(t>0\),
\[
 \limsup_{j\to\infty}\sup_{x\in I}|q_j(x)-q(x)|\le 2Dt .
\]
Hence \(q_j\to q\) uniformly on \(I\). Their derivatives are
uniformly bounded, so the same integration by parts and division
by \(1+i g'\) give \(H_j^*\overset{*}{\rightharpoonup}H^*\).
For the lower domain replace \(+t\) by \(-t\) throughout.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof-main}

\begin{lemma}\label{lem:local}
Suppose the Taylor coefficients of \(f\) are bounded.
Let \(B\) be the distribution associated with any right limit
of these coefficients, and put \(K=\supp B\).
If \(L\subseteq K\) is closed and the partial sums are uniformly
bounded on \(L\), then \(L\) has empty interior relative to \(K\).
\end{lemma}

\begin{proof}
Suppose instead that \(L\) contains a relative neighbourhood of
\(e^{ix_0}\in K\). Choose \(0<h<\pi/2\) so that, with
\(I=(x_0-2h,x_0+2h)\) and \(J=(x_0-h,x_0+h)\),
\begin{equation}\label{eq:local-set}
        e^{ix}\in K\ \Longleftrightarrow\ e^{ix}\in L
        \qquad(x\in I).
\end{equation}
Let \(M\) bound all \(|S_N|\) on \(L\) and use \(A,d,\Omega^\pm\)
from Lemma~\ref{lem:abel} for this set \(L\).

Write \(b_k=\widehat B(k)=\lim_j a_{n_j+k}\). By geometric
majorants, the functions in \eqref{eq:shifted} satisfy
\begin{equation}\label{eq:limits}
        F_{n_j}\to F=\sum_{k\ge0}b_kz^k\quad(|z|<1),\qquad
        P_{n_j}\to P=\sum_{k<0}b_kz^k\quad(|z|>1)
\end{equation}
locally uniformly. By Lemma~\ref{lem:right-limit}, \(F\) and
\(-P\) are the restrictions of a single holomorphic function \(C\)
on \(\C\setminus K\).

First, we bound \(G(w)=C(e^{iw})\) locally. By \eqref{eq:abel-ratio} and \eqref{eq:limits},
\begin{equation}\label{eq:off-axis}
        |G(x+iy)|\le 2M\left(1+\frac{d(x)}{|y|}\right)
        \qquad(y\ne0).
\end{equation}
We claim that
\begin{equation}\label{eq:local-bound}
        |G(x+iy)|\le16M\qquad(x\in J,\ y\ne0).
\end{equation}
If \(|y|\ge d(x)/2\), \eqref{eq:off-axis} gives \(|G(x+iy)|\le6M\).
Otherwise set \(r=d(x)/2>0\). Since \(x_0\in A\),
\(r\le |x-x_0|/2<h/2\). Thus \([x-r,x+r]\subset I\setminus A\).
By \eqref{eq:local-set}, \(G\) is holomorphic near the closed
disc \(|w-x|\le r\).

As in the proof of M.~Riesz's lemma
\cite[Theorem~2.1]{BreuerSimon2011}, consider
\[
        H(w)=\left(1-\frac{(w-x)^2}{r^2}\right)G(w).
\]
For \(w=u+iv\) on \(|w-x|=r\), we have \(d(u)\le d(x)+r=3r\)
and \(\big|1-(w-x)^2/r^2\big|=2|v|/r\).
Hence \eqref{eq:off-axis} yields
\[
        |H(w)|\le4M\left(\frac{|v|}{r}+3\right)\le16M
        \qquad(v\ne0).
\]
At \(x\pm r\) the factor vanishes. The maximum modulus principle
gives \(|H|\le16M\) throughout the disc. At \(x+iy\) the factor
is \(1+y^2/r^2\ge1\), proving \eqref{eq:local-bound}.

For the jump on \(A\cap J\), write \(F_n^+,P_n^-\) for the traces of \(F_n(e^{iw}),P_n(e^{iw})\)
from \(\Omega^+,\Omega^-\), respectively, and \(F^+,P^-\) for
the traces of the limits. By \eqref{eq:abel-cones},
\eqref{eq:limits}, and Lemma~\ref{lem:trace},
\[
        F_{n_j}^+\overset{*}{\rightharpoonup}F^+,\qquad
        P_{n_j}^-\overset{*}{\rightharpoonup}P^-
        \quad\text{in }L^\infty(J).
\]
On \(A\cap J\) both graph approaches are radial since \(d=0\)
there. For fixed \(n\), \eqref{eq:shift-identity} gives
\[
 F_n(e^{ix-t})+P_n(e^{ix+t})
 = e^{nt-inx}F_0(e^{ix-t})+o(1)\qquad(t\to0^+).
\]
The error is uniform in \(x\) since \(P_n\) is a Laurent polynomial.
Testing against \(\mathbf{1}_{A\cap J}\psi\) for \(\psi\in L^1(J)\)
and letting \(t\to0^+\) gives
\[
       F_n^+(x)+P_n^-(x)=e^{-inx}F_0^+(x)
       \qquad\text{for a.e. }x\in A\cap J.
\]
Now take \(n=n_j\). Since \(|F_0^+|\le4M\) a.e.,
\(\mathbf{1}_{A\cap J}F_0^+\psi\in L^1(J)\). The Riemann--Lebesgue
lemma and weak-* convergence of the traces yield
\begin{equation}\label{eq:zero-jump}
       F^+(x)+P^-(x)=0\qquad\text{for a.e. }x\in A\cap J.
\end{equation}

Finally, we recover \(B\) from the boundary jump. For \(t>0\) let
\[
 D_t(x)=F(e^{ix-t})+P(e^{ix+t})
       =\sum_{k\in\Z}b_k e^{-|k|t}e^{ikx}.
\]
Since \((b_k)\) is bounded and smooth tests have absolutely
summable Fourier coefficients, \(D_t\to B\) in \(\mathcal D'(\T)\).
Regard \(\varphi\in C_c^\infty(J)\) as a test on \(e^{iJ}\),
extended by zero to \(\T\). Then
\[
 2\pi\langle B,\varphi\rangle
 =\lim_{t\to0^+}\left(
   \int_{A\cap J}D_t(x)\varphi(x)\dd x+
   \int_{J\setminus A}D_t(x)\varphi(x)\dd x\right).
\]
The first integral tends to zero by the definition of the traces
and \eqref{eq:zero-jump}. For \(x\in J\setminus A\),
\eqref{eq:local-set} gives \(e^{ix}\notin K\), so
\(D_t(x)=G(x+it)-G(x-it)\to0\). By \eqref{eq:local-bound},
\(|D_t|\le32M\) on \(J\), so the second integral tends to zero
by dominated convergence. Thus \(B\) vanishes on the
open arc \(e^{iJ}\), contrary to \(e^{ix_0}\in\supp B\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If \(E=\varnothing\), \(f\) extends to a neighbourhood of
\(\overline\D\) and Cauchy's estimate suffices. Otherwise fix
\(\zeta_0\in E\). Taking differences gives
\[
        |a_n|\le2\sup_{N\ge0}|S_N(\zeta_0)|<\infty.
\]
If \(a_n\not\to0\), extract a right limit \((b_k)\) with
\(b_0\ne0\) along indices for which \(|a_n|\) stays bounded
away from zero. By Lemma~\ref{lem:right-limit}, the corresponding
distribution \(B\) has nonempty compact support \(K\subseteq E\).
By \eqref{eq:main-hypothesis},
\[
 K=\bigcup_{m=1}^\infty K_m,\qquad
 K_m=\{\zeta\in K: |S_N(\zeta)|\le m\ \text{for every }N\ge0\}.
\]
Each \(K_m\) is closed by continuity of the partial sums and has
empty interior in \(K\) by Lemma~\ref{lem:local}. This contradicts
the Baire category theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ransford}]
Theorem~\ref{thm:main} gives \(a_n\to0\). Fix a compact arc
\(I\subset\T\setminus E\) and choose a smooth cutoff \(\chi\)
supported in \(\T\setminus E\) and equal to one near \(I\).
For the boundary distribution \(U\) of \(f\), the product
\(\chi U\) is smooth, so its Fourier series converges uniformly
to \(f\) on \(I\). Put \(V=U-\chi U\). Since both \(\widehat U(k)\)
and \(\widehat{\chi U}(k)\) tend to zero as \(|k|\to\infty\),
so does \(\widehat V(k)\).

Choose a smooth function \(\eta\) equal to one near \(\supp V\)
and zero near \(I\). For \(e^{ix}\in I\) define, with value zero
near \(\theta=x\),
\[
        m_x(\theta)=\frac{\eta(\theta)}{1-e^{i(x-\theta)}}.
\]
The separation of \(\supp\eta\) from \(I\) gives a uniform
\(C^2\) bound on \(m_x\). Hence, by convolution and dominated
convergence,
\[
 \sup_{e^{ix}\in I}|\widehat{m_xV}(s)|
 \le C_I\sum_{k\in\Z}\frac{|\widehat V(s-k)|}{1+k^2}
 \longrightarrow0\qquad(|s|\to\infty).
\]
Pairing the Dirichlet kernel with \(V=\eta V\) gives
\[
 \sum_{k=-N}^N\widehat V(k)e^{ikx}
 = e^{-iNx}\widehat{m_xV}(-N)
   -e^{i(N+1)x}\widehat{m_xV}(N+1).
\]
Both terms tend uniformly to zero on \(I\). The symmetric sums
of \(U\) therefore converge uniformly to \(f\) on \(I\), and they
equal \(S_N(e^{ix})\) since \(\widehat U(k)=0\) for \(k<0\).
\end{proof}

\section{Final remarks}\label{sec:remarks}

\begin{remark}\label{rem:hypothesis}
For \(f(z)=(1-z)^{-1}\) we have
\(|S_N(\zeta)|\le2/|1-\zeta|\) at every \(\zeta\in\T\setminus\{1\}\),
yet \(a_n=1\) for all \(n\). Thus omitting even one singular point
can invalidate the conclusion.
\end{remark}

\begin{remark}\label{rem:measure}
The pointwise bound in \eqref{eq:main-hypothesis} can hold
without a uniform bound even on a singular set of positive length.
Take \(E=\{e^{ix}:0\le x\le1\}\), put
\(\zeta_j=e^{i2^{-j}}\), \(r_j=1-8^{-j}\), and choose a sequence
\((\eta_j)_{j\ge1}\) in \(E\setminus\{1\}\) dense in \(E\).
Let \(f=p+g\), where
\[
 p(z)=\sum_{j\ge1}\frac{4^{-j}}{1-r_j\overline{\zeta_j}z},
 \qquad
 g(z)=\sum_{j\ge1}2^{-j}\sum_{k\ge1}
                 \frac{(\overline{\eta_j}z)^k}{k^2}.
\]
The function \(p\) extends through \(\T\setminus\{1\}\), since
its poles accumulate only at \(1\) and the series converges
locally uniformly away from the poles and \(1\). With
\(D=z\,d/dz\),
\[
 D^2g(z)=\sum_{j\ge1}2^{-j}
        \frac{\overline{\eta_j}z}{1-\overline{\eta_j}z}.
\]
This series converges locally uniformly off \(E\), so two local
integrations extend \(g\) through \(\T\setminus E\).
Since \(\Re(w/(1-w))\ge-1/2\) for \(|w|<1\),
\[
 \Re D^2g(r\eta_j)\ge 2^{-j}\frac{r}{1-r}-\frac12
       \longrightarrow\infty\qquad(r\to1^-).
\]
Thus each \(\eta_j\) is singular for \(f\), and closedness gives
the full singular set \(E\).

The Taylor coefficients of \(g\) are absolutely summable.
For each fixed \(\zeta\in\T\), the geometric partial sums of the
\(j\)-th term of \(p\) are bounded by
\(2\cdot4^{-j}/|1-r_j\overline{\zeta_j}\zeta|\).
These bounds are summable in \(j\). Indeed, the denominator
tends to \(|1-\zeta|\) if \(\zeta\ne1\), and at \(1\) it is at
least \(r_j\sin(2^{-j})\ge c\,2^{-j}\) for some \(c>0\).
Thus the Taylor series of \(f\) converges everywhere on \(\T\)
by dominated convergence. The boundary sum of \(p\) at
\(\zeta_j\) has real part at least \(4^{-j}/(1-r_j)=2^j\),
since every summand has positive real part. As \(g\) is bounded,
the partial sums of \(f\) cannot be uniformly bounded on \(E\).
\end{remark}

\begin{remark}\label{rem:method}
Let \(K\) be the support of the distribution associated with
any nonzero right limit of bounded Taylor coefficients. With
\(K_m\) as in the proof of Theorem~\ref{thm:main}, the set
\[
 \{\zeta\in K:\sup_N|S_N(\zeta)|=\infty\}
    =\bigcap_{m\ge1}(K\setminus K_m)
\]
is a dense \(G_\delta\) in \(K\), since each \(K_m\) is nowhere
dense in \(K\) by Lemma~\ref{lem:local}.
\end{remark}

% Draft note: Generative AI (ChatGPT, OpenAI) was used in developing
% the proof and preparing the manuscript. Restore an accurate disclosure
% in the manuscript or submission form as required by the target journal.

\medskip
\noindent\textbf{Funding.} The authors received no funding for this work.

\smallskip
\noindent\textbf{Conflict of interest.} The authors declare no conflict of interest.

\end{document}